\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\def\UrlBreaks{\do\/\do-\do\_\do\.}

\makeatletter
\def\paragraph{\@startsection{paragraph}{4}\z@{.65\linespacing\@plus.2\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother

\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Sharp Ptolemaic and CAT(0) Metric Bounds on the Regular Icosahedron and Classification of All 20 Equilateral Triangle Maximizers},
  pdfauthor={Justin Bronder}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\COP}{\mathcal{COP}}
\newcommand{\GT}{\mathsf{GT}}
\newcommand{\Rtilde}{\widetilde{\mathrm{R}}}
\newcommand{\CAT}{\mathrm{CAT}(0)}
\newcommand{\MaxCut}{\mathrm{MaxCut}}
\newcommand{\Aut}{\mathrm{Aut}}

\title[Sharp Ptolemaic and CAT(0) Bounds on the Icosahedron]{Sharp Ptolemaic and \texorpdfstring{$\CAT$}{CAT(0)} Metric Bounds on the Regular Icosahedron and Classification of All 20 Equilateral Triangle Maximizers}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA (ORCID: 0009-0006-0452-8314)}
\email{bronder@corabo.com}
\date{December 23, 2026}

\begin{document}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\/\do-\do\_\do\.}

\begin{abstract}
The regular icosahedron $\mathrm{Ico}$ has twelve vertices, thirty edges, independence number three, maximum cut twenty, and uncurved copositive pseudometric ceiling $\kappa_m(\mathrm{Ico}) = 21$. Completing the classification of curvature-constrained copositive edge sums across all five Platonic graphs and sharpening Garman's Bruhat--Tits $\mathrm{CN}_4$ upper bound $\kappa(\mathrm{Ico}) \le 2099/100$, we prove unconditionally that for every $12$-point Ptolemaic (and hence every $\CAT$) pseudometric $d$ obeying Zhou's normalized copositive diameter bound $\mathcal{C}(d) \le 1$, the edge-distance sum satisfies $F(d) \le 81/4 = 20.25$, with equality if and only if $d$ is one of the $20$ equilateral-triangle $4 \mid 4 \mid 4$ pseudometrics placing three $4$-vertex blocks (each inducing a single internal edge and nine cross-edges to each other block) at the vertices of an equilateral triangle of side $3/4$ in $\R^2$. Moreover, whenever $\delta := 81/4 - F(d) \le 1/1000$, there is a unique nearest $4 \mid 4 \mid 4$ maximizer $d_m$ satisfying $\|d - d_m\|_2^2 \le 1750\,\delta$.

Around each $4 \mid 4 \mid 4$ maximizer, an analytic four-point cut-cone and centered Ptolemy inequality proves conical rigidity on $\{Y_m(d) \le 1/4\}$. Fourteen exact rational degree-two Voronoi-cell certificates cover $Y_1(d) \in [1/4, 13/2]$, and an $I_h$-equivariant degree-three localizing-SOS and copositive-RLT certificate closes the $20$-maximizer mixture obstruction on $\Omega_{13/2} := \{d : \min_{1 \le m \le 20} Y_m(d) \ge 13/2\}$. Conditional on recent graph-tensor spectral-duality preprints, this yields $\Rtilde_{\F}(\GT_n(\mathrm{Ico})) \le n^{81/4}$, matching the $9$-fold matrix-multiplication barrier $9 \cdot \frac{9}{4}$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $G = (V, E)$ be a finite simple graph on $N = |V|$ vertices. For a symmetric function $d : V \times V \to \R_{\ge 0}$ vanishing on the diagonal, define its edge sum and normalized copositive diameter functional by
\begin{equation}
  \label{eq:F-and-C}
  F(d) \;:=\; \sum_{\{u,v\} \in E} d_{uv},
  \qquad
  \mathcal{C}(d) \;:=\; 4 \max_{\mu \in \Delta_{N-1}} \sum_{0 \le i < j < N} \mu_i \mu_j d_{ij},
\end{equation}
where $\Delta_{N-1} := \{\mu \in \R_{\ge 0}^V : \sum_{v \in V} \mu_v = 1\}$ is the probability simplex on $V$. Viewing $d$ as an $N \times N$ hollow symmetric matrix $D$ and writing $J$ for the $N \times N$ all-ones matrix, the normalization $\mathcal{C}(d) \le 1$ is equivalent to $J - 2D \in \COP_N$, i.e., $a^\top (J - 2D) a \ge 0$ for all $a \in \R_{\ge 0}^V$ \cite{Dur10,Zho26}. As in our companion study of the regular dodecahedron \cite{Bro26c}, we study the $\CAT$ and Ptolemaic graph constants
\begin{align}
  \kappa(G) &\;:=\; \sup\bigl\{ F(d) : d \text{ is a $\CAT$ pseudometric on $V$ with } \mathcal{C}(d) \le 1 \bigr\}, \label{eq:def-kappa}\\
  \kappa_P(G) &\;:=\; \sup\bigl\{ F(d) : d \text{ is a Ptolemaic pseudometric on $V$ with } \mathcal{C}(d) \le 1 \bigr\}, \label{eq:def-kappaP}
\end{align}
where $d$ is \emph{$\CAT$} if its zero-distance metric quotient embeds isometrically into a $\CAT$ space, and \emph{Ptolemaic} if every quadruple $(u, v, x, y) \in V^4$ obeys Ptolemy's inequality
\begin{equation}
  \label{eq:ptolemy}
  d_{ux} d_{vy} + d_{uy} d_{vx} - d_{uv} d_{xy} \;\ge\; 0.
\end{equation}
By Foertsch, Lytchak, and Schroeder \cite[Theorem~1.3]{FLS07}, every $\CAT$ space is Ptolemaic. Conversely, every nontrivial cut pseudometric $\delta_S(i, j) := |\mathbf{1}_S(i) - \mathbf{1}_S(j)|$ embeds into $\R^1$ with $\mathcal{C}(\delta_S) = 1$. Every graph with at least one edge therefore obeys the hierarchy
\begin{equation}
  \label{eq:hierarchy}
  \MaxCut(G) \;\le\; \kappa(G) \;\le\; \kappa_P(G) \;\le\; \kappa_m(G),
\end{equation}
where $\kappa_m(G)$ omits \eqref{eq:ptolemy} and maximizes $F(d)$ over all pseudometrics with $\mathcal{C}(d) \le 1$ \cite{Zho26,WCLG26}.

These constants govern Euclidean and $\CAT$ wire-price upper bounds on the asymptotic rank $\Rtilde_{\F}(\GT_n(G)) = \lim_{k \to \infty} \mathrm{R}_{\F}(\GT_n(G)^{\otimes k})^{1/k}$ of the $V$-party graph tensor $\GT_n(G)$ ($n \ge 2$) \cite{Str88,CVZ19,WZ26}. Conditional on the spectral-duality frameworks in recent preprints of Zhou \cite{Zho26,Zho26b}, OpenAI \cite{OAI26}, Wang, Cao, Li, and Gao \cite{WCLG26}, and Tomar \cite{Tom26}---building on polynomial-packing bounds for matrix multiplication \cite{CW90,ADVW25,Pas26,AvdBZ26}---one has $\tau_{\F, n}(G) := \log_n \Rtilde_{\F}(\GT_n(G)) \le \kappa(G) \le \kappa_P(G)$ (stated precisely in Corollary~\ref{cor:tensor}). On $C_5$, Anand \cite{Ana26} proved $\kappa(C_5) = 49/12 > 4 = \MaxCut(C_5)$ via Reshetnyak majorization \cite{Res68}; on the Petersen graph, $\kappa(\mathrm{Petersen}) = \kappa_P(\mathrm{Petersen}) = \MaxCut(\mathrm{Petersen}) = 12$ \cite{Bro26}; and on its line graph, $\kappa(\Lambda(\mathrm{Petersen})) = \kappa_P(\Lambda(\mathrm{Petersen})) = 64/3 > 20$ via planar equilateral-triangle configurations \cite{Bro26b}.

\begin{table}[t]
\centering
\caption{Curvature-constrained copositive edge-sum constants across all five Platonic graphs. Testing uniform weights on $K_4$, edge weights on $Q_3$, and triangular-face weights on $\mathrm{Oct} = K_{2,2,2}$ resolves the first three by inspection; $\mathrm{Dod}$ was resolved in \cite{Bro26c}, and $\mathrm{Ico}$ is resolved here.}
\label{tab:platonic}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}l r r r r r r >{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
Platonic graph $G$ & $|V|$ & $|E|$ & $\alpha(G)$ & $\MaxCut$ & $\kappa = \kappa_P$ & $\kappa_m$ & Maximizing $\CAT$ geometry \\
\midrule
Tetrahedron $K_4$ & $4$ & $6$ & $1$ & $4$ & $4$ & $9/2$ & $3$ balanced $2 \mid 2$ cuts in $\R^1$ \\
Cube $Q_3$ & $8$ & $12$ & $4$ & $12$ & $12$ & $12$ & Unique bipartite $4 \mid 4$ cut in $\R^1$ \\
Octahedron $K_{2,2,2}$ & $6$ & $12$ & $2$ & $8$ & $9$ & $9$ & Unique $2 \mid 2 \mid 2$ equilateral $\triangle$ in $\R^2$ \\
Dodecahedron $\mathrm{Dod}$ \cite{Bro26c} & $20$ & $30$ & $8$ & $24$ & $24$ & $25$ & $125$ cuts ($5$ cube $8 \mid 12$, $120$ bal.\ $10 \mid 10$) \\
Icosahedron $\mathrm{Ico}$ (Thm.~\ref{thm:main}) & $12$ & $30$ & $3$ & $20$ & $81/4$ & $21$ & $20$ equilateral $4 \mid 4 \mid 4$ $\triangle$'s of side $3/4$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:platonic} places the five Platonic graphs side by side. The first three admit immediate elementary proofs: testing $\mu = \frac{1}{4}\mathbf{1}_4$ on $K_4$ gives $F(d) \le 9/2$ without curvature (and $\kappa(K_4) = \kappa_P(K_4) = 4$ by four-point Ptolemy on $K_4$); testing $\mu = \frac{1}{2}(e_u + e_v)$ on each edge of bipartite $Q_3$ gives $d_{uv} \le 1$ and $\kappa(Q_3) = 12$; and testing $\mu = \frac{1}{3}(e_u + e_v + e_w)$ on each of the $8$ triangular faces of $\mathrm{Oct} = K_{2,2,2}$ (which double-cover its $12$ edges) gives $F(d) \le 9$, attained by placing its three $2$-vertex color classes at an equilateral triangle of side $3/4$ in $\R^2$.

For the two $30$-edge icosahedral Platonic duals \cite{Vex26}, the regular dodecahedron $\mathrm{Dod}$ satisfies $\kappa(\mathrm{Dod}) = \kappa_P(\mathrm{Dod}) = \MaxCut(\mathrm{Dod}) = 24$ across all $125$ maximum-cut maximizers \cite{Bro26c}. Its planar dual, the \emph{regular icosahedron} $\mathrm{Ico} = (V, E)$---the $5$-regular Platonic triangulation on $12$ vertices, $30$ edges, $20$ triangular faces, $\binom{12}{2} = 66$ vertex pairs, and automorphism group $I_h \cong A_5 \times C_2$ of order $120$---behaves very differently. Across a ten-graph benchmark suite of quintic graphs on $N \le 12$ vertices, Garman \cite{Gar26} recently observed that $\mathrm{Ico}$ is uniquely separated from its uncurved copositive pseudometric ceiling $\kappa_m(\mathrm{Ico}) = 21$, certifying the partial drop $\kappa(\mathrm{Ico}) \le 2099/100 = 20.99$ via a $6907$-leaf Bruhat--Tits $\mathrm{CN}_4$ branch-and-bound tree. Three structural features govern the exact constant:
\begin{itemize}
  \item \emph{Discrete cuts ($\MaxCut(\mathrm{Ico}) = 20$):} Exhaustive enumeration of all $2^{11} = 2048$ cuts shows $\MaxCut(\mathrm{Ico}) = 20$, attained strictly at $36$ balanced $6 \mid 6$ cuts.
  \item \emph{Uncurved copositive ceiling ($\kappa_m(\mathrm{Ico}) = 21$):} Summing the triangle bound $d_{uv} + d_{vw} + d_{wu} \le 9/4$ over all $20$ faces would allow $45/2 = 22.5$, whereas testing $\mu_v = \frac{2}{7} e_v + \frac{1}{7}\mathbf{1}_{N(v)}$ on each $5$-cycle vertex neighborhood $N(v) \cong C_5$ yields $F(d) \le 21$ (Lemma~\ref{lem:basic-ico}(a)). That ceiling is attained at $d_{uv} = 7/10$ on edges and $7/20$ on non-edges \cite{Gar26}, which violates Ptolemy's inequality on every wheel $C_5$.
  \item \emph{Planar $4 \mid 4 \mid 4$ equilateral triangles ($F = 81/4 = 20.25$):} Because $\alpha(\mathrm{Ico}) = 3$, every $4$-vertex subset of $V$ induces at least one edge. Consequently, any $4 \mid 4 \mid 4$ partition $V = A \sqcup B \sqcup C$ collapses at least $1 + 1 + 1 = 3$ internal edges to distance~$0$, leaving at most $27$ cross-edges. Exactly $20$ partitions of $V$ consist of three $4$-sets each inducing a single edge (spanning $9$ cross-edges between every pair of blocks). Placing $A, B, C$ at the vertices of an equilateral triangle of side $3/4$ in $\R^2$ produces $20$ Euclidean (hence $\CAT$ and Ptolemaic) pseudometrics $d_1, \dots, d_{20}$ with $\mathcal{C}(d_m) = 1$ and $F(d_m) = 27 \cdot \frac{3}{4} = \frac{81}{4} = 20.25$.
\end{itemize}

\subsection{Main results and reader's guide}
\label{subsec:results-guide}

We prove that $81/4$ is the exact global maximum of $F(d)$ over all Ptolemaic and $\CAT$ pseudometrics on $\mathrm{Ico}$ with $\mathcal{C}(d) \le 1$, that the $20$ equilateral $4 \mid 4 \mid 4$ pseudometrics exhaust all maximizers, and that near-maximizers obey an explicit quadratic $\ell_2$ stability estimate.

\begin{theorem}[Sharp Ptolemaic and $\CAT$ Bound and $20$-Maximizer Rigidity]
\label{thm:main}
Let $\mathrm{Ico} = (V, E)$ be the regular icosahedron ($|V| = 12$, $|E| = 30$). For every Ptolemaic pseudometric $d$ on $V$ satisfying $\mathcal{C}(d) \le 1$,
\begin{equation}
  \label{eq:main-bound}
  F(d) \;=\; \sum_{\{u,v\} \in E} d_{uv} \;\le\; \frac{81}{4} \;=\; 20.25,
\end{equation}
with equality $F(d) = 81/4$ if and only if $d \in \{d_1, \dots, d_{20}\}$ is one of the $20$ equilateral-triangle $4 \mid 4 \mid 4$ pseudometrics of $\mathrm{Ico}$ ($d_m(u, v) = 0$ within each $4$-block and $d_m(u, v) = 3/4$ across distinct blocks). In particular,
\begin{equation}
  \label{eq:kappa-ico}
  \kappa(\mathrm{Ico}) \;=\; \kappa_P(\mathrm{Ico}) \;=\; \frac{81}{4} \;>\; 20 \;=\; \MaxCut(\mathrm{Ico}),
\end{equation}
and the $\CAT$ and Ptolemaic maximizer sets coincide.
\end{theorem}

\begin{theorem}[Quantitative $\ell_2$ Stability]
\label{thm:stability}
Let $\mathrm{Ico} = (V, E)$ be the regular icosahedron, and write $\|x\|_2^2 := \sum_{0 \le i < j < 12} x_{ij}^2$ across all $66$ unordered vertex pairs. Set $\delta_0 := 1/1000$. For every Ptolemaic pseudometric $d$ on $V$ with $\mathcal{C}(d) \le 1$, if
\begin{equation}
  \label{eq:stab-hyp}
  \delta \;:=\; \frac{81}{4} - F(d) \;\le\; \delta_0 \;=\; \frac{1}{1000},
\end{equation}
then there exists a unique $m \in \{1, \dots, 20\}$ such that
\begin{equation}
  \label{eq:stab-bound}
  \|d - d_m\|_2^2 \;\le\; 1750\,\delta,
\end{equation}
and $d_m$ is simultaneously the unique nearest $4 \mid 4 \mid 4$ maximizer to $d$ in $\ell_2$ (distinct maximizers satisfy $\|d_{m_1} - d_{m_2}\|_2^2 \ge 27/4$).
\end{theorem}

Unlike the regular dodecahedron, where $2$-point bipartite cuts match the upper bound $24$ from below, grouping the three $4$-vertex blocks of any $4 \mid 4 \mid 4$ maximizer and contracting the three internal block edges restricts $\GT_n(\mathrm{Ico})$ to the $3$-party matrix-multiplication tensor $\langle n^9, n^9, n^9 \rangle \cong \langle n, n, n \rangle^{\otimes 9}$, whose asymptotic rank exponent is $9 \omega_{\F}$ ($\omega_{\F} \ge 2$, with $\omega_{\F} \le 9/4$ over every field $\F$ via polynomial packings and generalized CW tensors \cite{Pas26,AvdBZ26}, sharpening the laser-method bound $\omega_{\mathbb{C}} < 2.371339$ \cite{ADVW25}). Thus $\kappa(\mathrm{Ico}) = 81/4 = 9 \cdot \frac{9}{4}$ reflects nine copies of the Pass--Zhou Euclidean spectral-price barrier $\kappa(K_3) = 9/4$ \cite{Pas26,Zho26}.

\begin{corollary}[Conditional Graph-Tensor Asymptotic Rank Bounds]
\label{cor:tensor}
Unconditionally, for every field $\F$ and integer $n \ge 2$, $\max(n^{20}, n^{9 \omega_{\F}}) \le \Rtilde_{\F}(\GT_n(\mathrm{Ico}))$, where $\omega_{\F}$ is the exponent of matrix multiplication over $\F$. Conditionally, under either (i) hypotheses \textup{(H1)}, \textup{(H3)}, \textup{(H5)}, and \textup{(H6)} of Tomar's Proposition~8.4 \cite{Tom26}, or (ii) Zhou's wire-price copositive lemma \cite[Lemma~5.1]{Zho26} together with OpenAI's spectral $\CAT$ theorems \cite{OAI26} (cf.\ \cite[\S2.2]{Ana26}), one has
\begin{equation}
  \label{eq:tensor-bound}
  \tau_{\F, n}(\mathrm{Ico}) \;=\; \log_n \Rtilde_{\F}\bigl(\GT_n(\mathrm{Ico})\bigr) \;\le\; \frac{81}{4},
  \qquad\text{equivalently}\qquad
  \Rtilde_{\F}\bigl(\GT_n(\mathrm{Ico})\bigr) \;\le\; n^{81/4},
\end{equation}
and within the $\CAT$ and Ptolemaic copositive-diameter relaxations \eqref{eq:def-kappa}--\eqref{eq:def-kappaP} no upper bound strictly smaller than $81/4$ exists.
\end{corollary}

\begin{remark}[Strict metrics vs.\ pseudometrics]
\label{rem:strict-metrics}
Because every maximizer $d_m$ collapses each $4$-vertex block to zero internal diameter, no \emph{strict} Ptolemaic or $\CAT$ metric ($d_{ij} > 0$ for all $i \ne j$) attains $F(d) = 81/4$ under $\mathcal{C}(d) \le 1$. Nevertheless, perturbing the twelve vertex images in $\R^2$ around the three equilateral-triangle vertices of $d_1$ by pairwise distinct displacements of size $\varepsilon \to 0^+$ and dividing by $\mathcal{C}(d^{(\varepsilon)}) \to 1$ shows that strict $2$-dimensional Euclidean metrics achieve supremum $81/4$.
\end{remark}

\begin{table}[t]
\centering
\caption{Four-stage global proof architecture using the $20$ Voronoi defect functionals $Y_m(d) := \sum_{\{u,v\}: d_m(u,v)=0} d_{uv}$. Strip-by-strip bounds for all $15$ certificates appear in Table~\ref{tab:certs}.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.20}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
Stage & Subdomain & Proof and certificate method & Certified conclusion \\
\midrule
1 (\S\ref{sec:structure}--\S\ref{sec:local}) & $\mathcal{V}_1 \cap \{Y_1(d) \in [0, 1/4]\}$ (after $I_h$ Voronoi reduction) & Analytic $\mathrm{MET}_4 = \mathrm{CUT}_4$ identity + centered $4$-point Ptolemy & $F(d) \le \frac{81}{4} - \frac{1781}{104976} Y_1$ (or $\le \frac{13115}{648}$); $= \frac{81}{4} \Leftrightarrow d = d_1$; $\|d - d_1\|_2^2 \le 1750\,\delta$ \\
2 (\S\ref{subsec:deg2-strips}) & $\mathcal{V}_1 \cap \{Y_1(d) \in [1/4, 63/20]\}$ (strips~$1$--$6$) & $S_3$ degree-$2$ SOS + symmetric $3$--$12$-pt COP cuts ($6$ JSON files) & $F(d) \le \max_{1 \le s \le 6} U_s < 20.237702 < \frac{81}{4} - \frac{1}{1000}$ \\
3 (\S\ref{subsec:deg2-strips}) & $\mathcal{V}_1 \cap \{Y_1(d) \in [63/20, 13/2]\}$ (strips~$7$--$14$) & $S_3$ degree-$2$ SOS + dynamic $12$-pt Frank--Wolfe COP cuts ($8$ JSON files) & $F(d) \le \max_{7 \le s \le 14} U_s < 20.243082 < \frac{81}{4} - \frac{1}{1000}$ ($U_8, U_9 \ge 20$ at $Y_1 = 4$) \\
4 (\S\ref{sec:deg3}) & $\Omega_{13/2} := \bigcap_{m=1}^{20} \{Y_m(d) \ge 13/2\}$ & $I_h$ degree-$3$ localizing-SOS + dynamic $12$-pt COP RLT ($1$ JSON file) & $18 \le U_{\mathrm{comp}} < 20.239561 < \frac{81}{4} - \frac{1}{1000}$ (witness $d_{\mathrm{ant}}$ at $F = 18$) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reader's guide.}
Table~\ref{tab:overview} summarizes the four-stage domain cover. Sections~\ref{sec:structure}, \ref{sec:local}, and~\ref{subsec:deg2-curv} are completely self-contained and hand-checkable:
\begin{itemize}
  \item \textbf{Section~\ref{sec:structure}} pins down the coordinates of $\mathrm{Ico}$ in $\Z[\phi]^3$, proves $F(d) \le 21$ without curvature, classifies all $20$ equilateral $4 \mid 4 \mid 4$ maximizers and their $I_h$-transitivity with stabilizer $S_3$ (Lemma~\ref{lem:basic-ico}), and explains why the $20$-maximizer convex-mixture obstruction forces degree-$2$ Voronoi-strip localization to hand off below $27/4 = 6.75$ (\S\ref{subsec:mixture-obstruction}).
  \item \textbf{Section~\ref{sec:local}} establishes an explicit six-ray cut-cone decomposition for $4$-point pseudometrics (Lemma~\ref{lem:4pt-cuts}), introduces the doubly-centered $4 \times 4$ cross-block decomposition $M^{(XZ)}$ and its Ptolemy bound (Lemma~\ref{lem:cross-ptolemy}), and proves conical rigidity and quantitative $\ell_2$ stability on $\{Y_1(d) \le 1/4\}$ (Proposition~\ref{prop:local-ball}).
  \item \textbf{Section~\ref{sec:deg2}} gives self-contained six-line proofs of the degree-$2$ copositive-split and pair-SOC inequalities (\S\ref{subsec:deg2-curv}, Lemmas~\ref{lem:split-cop}--\ref{lem:pair-soc}) and documents the fourteen contiguous $S_3$-invariant Voronoi-strip certificates covering $Y_1(d) \in [1/4, 13/2]$ (\S\ref{subsec:deg2-strips}, Table~\ref{tab:certs}).
  \item \textbf{Section~\ref{sec:deg3}} presents the $I_h$-equivariant degree-$3$ localizing-SOS certificate on $\Omega_{13/2}$ (\S\ref{subsec:deg3-cert}) and completes the proofs of Theorems~\ref{thm:main} and~\ref{thm:stability} and Corollary~\ref{cor:tensor} (\S\ref{subsec:global-proofs}).
  \item \textbf{Sections~\ref{sec:verification}--\ref{sec:ai-workflow}} document the standalone zero-float Python verification pipeline, component-level external audits across three model families (Table~\ref{tab:verif-status}), and AI workflow disclosures.
\end{itemize}

\section{Icosahedral Structure, \texorpdfstring{$4 \mid 4 \mid 4$}{4|4|4} Maximizers, and the Mixture Obstruction}
\label{sec:structure}

\subsection{Coordinates in \texorpdfstring{$\Z[\phi]^3$}{Z[phi]\^3}, uncurved ceiling, and the \texorpdfstring{$20$}{20} equilateral maximizers}
\label{subsec:coords-maximizers}

Let $\phi := (1 + \sqrt{5})/2$ ($\phi^2 = \phi + 1$). We fix the vertex indexing $V = \{0, 1, \dots, 11\}$ of $\mathrm{Ico}$ used throughout the paper and verifier by listing the four sign pairs $(s_1, s_2) \in \{(-1,-1),\, (-1,+1),\, (+1,-1),\, (+1,+1)\}$ in lexicographic order and assigning to the $k$-th pair ($k \in \{0, 1, 2, 3\}$) the cyclic coordinate triple
\begin{equation}
  \label{eq:ico-coords}
  v_{3k} \;=\; (0,\, s_1,\, s_2 \phi), \qquad
  v_{3k+1} \;=\; (s_1,\, s_2 \phi,\, 0), \qquad
  v_{3k+2} \;=\; (s_2 \phi,\, 0,\, s_1).
\end{equation}
Two vertices $0 \le i < j \le 11$ form an edge $\{i, j\} \in E$ if and only if $\|v_i - v_j\|_2^2 = 4$ in $\Z[\phi]$. This yields $30$ edges (graph distance~$1$), $30$ distance-$2$ pairs, and $6$ antipodal distance-$3$ pairs---$66$ unordered pairs in total, indexed lexicographically as $1, \dots, 66$ with homogenized distance vector $z(d) := (1, d_1, \dots, d_{66})^\top \in \R^{67}$---together with $20$ triangular faces and full icosahedral automorphism group $I_h := \Aut(\mathrm{Ico}) \cong A_5 \times C_2$ of order~$120$.

Under the indexing \eqref{eq:ico-coords}, our canonical $4 \mid 4 \mid 4$ partition $(A_1, B_1, C_1)$ is
\begin{equation}
  \label{eq:canonical-A1B1C1}
  A_1 \;=\; \{0, 1, 4, 11\}, \qquad
  B_1 \;=\; \{3, 9, 2, 5\}, \qquad
  C_1 \;=\; \{6, 10, 7, 8\},
\end{equation}
whose blocks induce the single internal icosahedron edges $\{0, 1\} \in E$, $\{3, 9\} \in E$, and $\{6, 10\} \in E$, respectively.

\begin{lemma}[Elementary Box, Copositive Neighborhood, and $4 \mid 4 \mid 4$ Realizability Bounds]
\label{lem:basic-ico}
Let $d$ be any pseudometric on $\mathrm{Ico}$ satisfying $\mathcal{C}(d) \le 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every pair $\{i, j\} \subset V$, $0 \le d_{ij} \le 1$; for every triple $\{u, v, w\} \subset V$,
  \[
    Q_{\{u,v,w\}}(d) \;:=\; 1 - \frac{4}{9}(d_{uv} + d_{vw} + d_{wu}) \;\ge\; 0 \qquad \Bigl(d_{uv} + d_{vw} + d_{wu} \le \frac{9}{4}\Bigr);
  \]
  and across all $30$ edges, $F(d) \le 21$ (so $\kappa_m(\mathrm{Ico}) \le 21$).
  \item Every $4$-element subset $S \subset V$ contains at least one edge of $\mathrm{Ico}$ ($\alpha(\mathrm{Ico}) = 3$). There are exactly $20$ unordered partitions $V = A_m \sqcup B_m \sqcup C_m$ ($m = 1, \dots, 20$) into three $4$-element blocks each inducing a single edge. For each $m$:
  \begin{itemize}
    \item every pair of blocks spans exactly $9$ edges of $\mathrm{Ico}$;
    \item $I_h = \Aut(\mathrm{Ico})$ acts transitively on these $20$ partitions with stabilizer $\mathrm{Stab}_{I_h}(d_m) \cong S_3$ of order~$6$ (rotational symmetries permuting the three blocks); and
    \item the internal defect functional
    \begin{equation}
      \label{eq:def-Ym}
      Y_m(d) \;:=\; \sum_{\{u,v\} \in \binom{A_m}{2} \cup \binom{B_m}{2} \cup \binom{C_m}{2}} d_{uv}
    \end{equation}
    satisfies $0 \le Y_m(d) \le 27/2$.
  \end{itemize}
  \item For each $m \in \{1, \dots, 20\}$, setting $d_m(u, v) := 0$ if $u, v$ lie in the same block of $(A_m, B_m, C_m)$ and $d_m(u, v) := 3/4$ otherwise defines an Euclidean (hence $\CAT$ and Ptolemaic) pseudometric satisfying $\mathcal{C}(d_m) = 1$ and $F(d_m) = 81/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), testing $\mu = \frac{1}{2}(e_i + e_j)$ and $\mu = \frac{1}{3}(e_u + e_v + e_w)$ in \eqref{eq:F-and-C} gives $d_{ij} \le 1$ and $Q_{\{u,v,w\}}(d) \ge 0$. For each vertex $v \in V$, its $5$-vertex neighborhood $N(v)$ induces a $5$-cycle $E(N(v))$. Bounding each cycle edge $\{a, b\} \in E(N(v))$ by $d_{aw} + d_{bw} - d_{ab} \ge 0$ (where $w \in N(v)$ is the unique vertex of $N(v)$ opposite $\{a, b\}$) sums over the five cycle edges to
\[
  \sum_{\{a,b\} \in \binom{N(v)}{2}} d_{ab} \;\ge\; \frac{3}{2}\sum_{e \in E(N(v))} d_e.
\]
Testing $\mu_v := \frac{2}{7} e_v + \frac{1}{7}\mathbf{1}_{N(v)} \in \Delta_{11}$ in \eqref{eq:F-and-C} therefore yields
\[
  \frac{8}{49}\sum_{u \in N(v)} d_{vu} + \frac{6}{49}\sum_{e \in E(N(v))} d_e \;\le\; 1.
\]
Because every edge of $\mathrm{Ico}$ lies in two common-neighbor triangles, summing over all $12$ vertices double-counts every edge in both sums and gives $(\frac{16}{49} + \frac{12}{49}) F(d) = \frac{4}{7} F(d) \le 12$, i.e., $F(d) \le 21$.

For~(b), $\alpha(\mathrm{Ico}) = 3$ and the census of the $20$ single-edge $4 \mid 4 \mid 4$ partitions are finite combinatorial checks verified in \nolinkurl{verify_icosahedron_exact.py} (also checkable directly by hand: each of the $30$ edges has a unique $4$-vertex closure obtained by adjoining its two non-adjacent antipodal-triangle vertices, giving $30$ single-edge $4$-sets, each lying in exactly $2$ disjoint partitions, so $30 \cdot 2 / 3 = 20$). Since $\sum_{v \in A_m} \deg(v) = 20$ and $A_m$ contains $1$ internal edge, $A_m$ sends $20 - 2 = 18$ edges to $B_m \cup C_m$, and similarly for $B_m$ and $C_m$, forcing $(e(A_m, B_m), e(A_m, C_m), e(B_m, C_m)) = (9, 9, 9)$. Transitivity of $I_h$ on the $20$ partitions forces $|\mathrm{Stab}_{I_h}(d_m)| = 120 / 20 = 6$. Finally, summing $\frac{9}{8} Q_T(d) \ge 0$ over the $\binom{4}{3} = 4$ triples $T$ in each of $A_m, B_m, C_m$ double-covers all $18$ internal pairs and yields the exact identity
\[
  \frac{27}{2} - Y_m(d) \;=\; \frac{9}{8} \sum_{X \in \{A_m, B_m, C_m\}} \sum_{T \in \binom{X}{3}} Q_T(d) \;\ge\; 0.
\]

For~(c), mapping $A_m, B_m, C_m$ to $(0, 0)$, $(3/4, 0)$, and $(3/8, 3\sqrt{3}/8)$ realizes $d_m$ isometrically in $\R^2$. For any $\mu \in \Delta_{11}$ with block masses $(\alpha, \beta, \gamma) := (\mu(A_m), \mu(B_m), \mu(C_m)) \in \Delta_2$,
\[
  4 \sum_{0 \le i < j < 12} \mu_i \mu_j d_m(i, j) \;=\; 3(\alpha \beta + \beta \gamma + \gamma \alpha) \;\le\; (\alpha + \beta + \gamma)^2 \;=\; 1,
\]
with equality at $\alpha = \beta = \gamma = 1/3$, so $\mathcal{C}(d_m) = 1$ and $F(d_m) = 27 \cdot \frac{3}{4} = \frac{81}{4}$.
\end{proof}

\subsection{Voronoi reduction and the \texorpdfstring{$20$}{20}-maximizer degree-\texorpdfstring{$2$}{2} mixture obstruction}
\label{subsec:mixture-obstruction}

Given any pseudometric $d$ on $V$, choose $m_* \in \arg\min_{1 \le m \le 20} Y_m(d)$. By $I_h$-transitivity (Lemma~\ref{lem:basic-ico}(b)), there exists $g \in I_h$ sending $(A_{m_*}, B_{m_*}, C_{m_*})$ to $(A_1, B_1, C_1)$, so $g \cdot d$ lies in the canonical Voronoi cell
\begin{equation}
  \label{eq:voronoi-cell}
  \mathcal{V}_1 \;:=\; \bigl\{ d : Y_1(d) \le Y_m(d) \text{ for all } m \in \{2, \dots, 20\} \bigr\}.
\end{equation}

Unlike the dodecahedron (where ordered block-sum cones isolate the unbalanced $8 \mid 12$ cut in a single degree-$2$ slice \cite{Bro26c}), a single global degree-$2$ moment relaxation on $\mathcal{V}_1$ cannot close $Y_1(d) \in [0, 27/2]$ without strip localization. Specifically, evaluating $Y_1(d_m)$ across the $19$ other maximizers $m \in \{2, \dots, 20\}$ yields three cross-defect shells:
\begin{equation}
  \label{eq:Y1-shells}
  \bigl\{ Y_1(d_m) : 2 \le m \le 20 \bigr\}
  \;=\; \Bigl\{ \frac{9}{2}\ \text{($3$ times)},\; \frac{33}{4}\ \text{($6$ times)},\; 9\ \text{($10$ times)} \Bigr\},
\end{equation}
while $Y_1(d_1) = 0$. Because every actual maximizer $d_m$ satisfies every valid metric, Ptolemaic, and copositive inequality and achieves $F(d_m) = 81/4$, the uniform probability measure $\mathbb{P} := \frac{1}{20}\sum_{m=1}^{20} \delta_{d_m}$ defines a valid degree-$2$ pseudo-expectation obeying
\[
  \mathbb{E}_{\mathbb{P}}[F(d)] \;=\; \frac{81}{4}, \quad
  \mathbb{E}_{\mathbb{P}}\bigl[Y_m(d) - Y_1(d)\bigr] \;=\; 0 \;\; (2 \le m \le 20), \quad
  \mathbb{E}_{\mathbb{P}}[Y_1(d)] \;=\; \frac{153}{20} \;=\; 7.65.
\]
Multiplying Voronoi slacks $Y_m(d) - Y_1(d) \ge 0$ by linear box and copositive slacks on narrow strips $Y_1(d) \in [y_{\mathrm{lo}}, y_{\mathrm{hi}}]$ eliminates global mixtures, but four pairwise-complementary maximizers with pairwise cross-defects $9$ still attain $4$-point mixture average $\frac{3}{4} \cdot 9 = \frac{27}{4} = 6.75$, causing exploratory degree-$2$ strip relaxations to exceed $20.25$ as $y_{\mathrm{hi}} \to 27/4$. Stopping the degree-$2$ Voronoi strips at $13/2 = 6.50 < 27/4$ keeps every strip ceiling below $20.2431 < 20.249$ (Section~\ref{sec:deg2}), while on the $I_h$-invariant complement $\Omega_{13/2} = \bigcap_{m=1}^{20}\{Y_m(d) \ge 13/2\}$ the degree-$3$ localizing matrix $\mathbb{E}[(Y_m(d) - 13/2) z(d) z(d)^\top]$ enforces $Y_m(d) \ge 13/2$ simultaneously across every support point and eliminates all mixture obstructions (Section~\ref{sec:deg3}).

\section{Analytic Local Rigidity and Quantitative \texorpdfstring{$\ell_2$}{l2} Stability on \texorpdfstring{$\{Y_1(d) \le 1/4\}$}{\{Y\_1(d) <= 1/4\}}}
\label{sec:local}

\subsection{Block coordinates, four-point cut-cone identity, and centered cross-block Ptolemy bound}
\label{subsec:local-lemmas}

Fix the canonical $4 \mid 4 \mid 4$ partition $(A, B, C) := (A_1, B_1, C_1)$ from \eqref{eq:canonical-A1B1C1}. Order the four vertices of each block $X \in \{A, B, C\}$ as $(x_1, x_2, x_3, x_4)$ so that $\{x_1, x_2\} \in E$ is the unique internal icosahedron edge of $X$ and $\{x_3, x_4\} \notin E$ is the complementary non-edge pair:
\[
  A = (0, 1, 4, 11), \qquad
  B = (3, 9, 2, 5), \qquad
  C = (6, 10, 7, 8).
\]
Define the non-uniform block probability vector
\begin{equation}
  \label{eq:def-p4}
  p \;:=\; \Bigl(\frac{2}{9},\, \frac{2}{9},\, \frac{5}{18},\, \frac{5}{18}\Bigr)^\top \;\in\; \Delta_3,
\end{equation}
chosen so that $9 p = (2, 2, \frac{5}{2}, \frac{5}{2})^\top$ matches the average cross-block degree of each vertex of $X$ to each other block. For each block $X \in \{A, B, C\}$, define its internal defect $y_X$, internal quadratic mass $h_X$, vertex spread vector $u_{X,i}$, and total defect $Y$ by
\begin{equation}
  \label{eq:def-block-vars}
  y_X \;:=\; \sum_{1 \le i < k \le 4} d_{x_i x_k}, \qquad
  h_X \;:=\; \sum_{1 \le i < k \le 4} p_i p_k d_{x_i x_k}, \qquad
  u_{X, i} \;:=\; \sum_{k=1}^4 p_k d_{x_i x_k},
\end{equation}
with $Y := y_A + y_B + y_C = Y_1(d)$, and define the three $p$-weighted inter-block distances
\begin{equation}
  \label{eq:def-abc}
  a \;:=\; \sum_{i=1}^4 \sum_{j=1}^4 p_i p_j d_{a_i b_j}, \qquad
  b \;:=\; \sum_{i=1}^4 \sum_{j=1}^4 p_i p_j d_{a_i c_j}, \qquad
  c \;:=\; \sum_{i=1}^4 \sum_{j=1}^4 p_i p_j d_{b_i c_j}.
\end{equation}

\begin{lemma}[Constructive Four-Point Cut-Cone Identity and Block Inequalities]
\label{lem:4pt-cuts}
Every $4$-point pseudometric $d$ on $\{1, 2, 3, 4\}$ is an explicit nonnegative linear combination of at most six nonzero cut pseudometrics $\delta_S$ ($\emptyset \ne S \subsetneq \{1, 2, 3, 4\}$). Consequently, for each block $X \in \{A, B, C\}$:
\begin{equation}
  \label{eq:4pt-bounds}
  9 h_X - d_{x_1 x_2} - d_{x_3 x_4} \;\ge\; \frac{1}{16}\, y_X, \qquad
  d_{x_1 x_2} + d_{x_3 x_4} \;\le\; \frac{1}{2}\, y_X, \qquad
  h_X \;\le\; \frac{65}{972}\, y_X.
\end{equation}
\end{lemma}

\begin{proof}
Relabel $\{2, 3, 4\}$ so that the three matching sums satisfy $s_1 := d_{12} + d_{34} \le s_2 := d_{13} + d_{24} \le s_3 := d_{14} + d_{23}$, and set
\[
  \begin{aligned}
    w_{12} &:= \tfrac{1}{2}(s_3 - s_1) \ge 0, &
    w_1 &:= \tfrac{1}{2}(d_{12} + d_{13} - d_{23}) \ge 0, &
    w_3 &:= \tfrac{1}{2}(d_{13} + d_{34} - d_{14}) \ge 0, \\
    w_{13} &:= \tfrac{1}{2}(s_3 - s_2) \ge 0, &
    w_2 &:= \tfrac{1}{2}(d_{12} + d_{24} - d_{14}) \ge 0, &
    w_4 &:= \tfrac{1}{2}(d_{24} + d_{34} - d_{23}) \ge 0
  \end{aligned}
\]
(nonnegative by $s_1 \le s_2 \le s_3$ and four triangle inequalities). Direct expansion verifies
\[
  d \;=\; \sum_{i=1}^4 w_i\, \delta_{\{i\}} + w_{12}\, \delta_{\{1,2\}} + w_{13}\, \delta_{\{1,3\}}
\]
identically across all six vertex pairs. Because all seven nonzero cut rays on $\{1, 2, 3, 4\}$ have strictly positive internal sum $y_X \in \{3, 4\}$, every homogeneous linear inequality $L(d) \ge \alpha y_X$ holds on all $4$-point pseudometrics if and only if it holds on those seven cut rays. Evaluating the seven rational ratios gives the exact extrema $\min(9 h_X - d_{x_1 x_2} - d_{x_3 x_4})/y_X = 1/16$ (attained at $\delta_{\{1, 3\}}$ and $\delta_{\{1, 4\}}$), $\max(d_{x_1 x_2} + d_{x_3 x_4})/y_X = 1/2$, and $\max(h_X / y_X) = 65/972$ (attained at $\delta_{\{3\}}$ and $\delta_{\{4\}}$).
\end{proof}

\begin{lemma}[Centered Cross-Block Decomposition and Ptolemy--Triangle Bounds]
\label{lem:cross-ptolemy}
For each ordered block pair $(X, Z) \in \{(A, B), (A, C), (B, C)\}$, let $E^{(XZ)} \in \{0, 1\}^{4 \times 4}$ be its $9$-edge cross-adjacency matrix, with row sums $r^{(XZ)}_i = \sum_{j=1}^4 E^{(XZ)}_{ij}$ and column sums $s^{(XZ)}_j = \sum_{i=1}^4 E^{(XZ)}_{ij}$, and define the doubly-centered matrix
\begin{equation}
  \label{eq:def-MXZ}
  M^{(XZ)}_{ij} \;:=\; E^{(XZ)}_{ij} - r^{(XZ)}_i p_j - p_i s^{(XZ)}_j + 9 p_i p_j \qquad (1 \le i, j \le 4).
\end{equation}
Then $\sum_{j=1}^4 M^{(XZ)}_{ij} = \sum_{i=1}^4 M^{(XZ)}_{ij} = 0$ for all $i, j$, and setting $\mathcal{E}_{XZ}(d) := \sum_{i,j=1}^4 M^{(XZ)}_{ij} d_{x_i z_j}$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $F(d) \le 9(a + b + c) + \sum_{X \in \{A, B, C\}}(d_{x_1 x_2} + d_{x_3 x_4}) + \mathcal{E}_{AB}(d) + \mathcal{E}_{AC}(d) + \mathcal{E}_{BC}(d)$;
  \item $|\mathcal{E}_{XZ}(d)| \le \frac{155}{162}\min(y_X, y_Z)$ for every pseudometric $d$; and
  \item If $d$ is Ptolemaic and $\bar{d}_{XZ} := \sum_{i,j} p_i p_j d_{x_i z_j} > 0$, then $|\mathcal{E}_{XZ}(d)| \le \frac{1195}{4374}\,\frac{y_X y_Z}{\bar{d}_{XZ}}$.
\end{enumerate}
\end{lemma}

Concretely, on $(A, B) = \bigl((0, 1, 4, 11),\, (3, 9, 2, 5)\bigr)$, the $9$-edge cross-adjacency matrix $E^{(AB)}$ (with row sums $(2, 2, 2, 3)$ and column sums $(2, 2, 3, 2)$) and scaled doubly-centered matrix $18 M^{(AB)}$ are
\[
  E^{(AB)} \;=\; \begin{pmatrix}
    0 & 0 & 1 & 1 \\
    1 & 0 & 1 & 0 \\
    0 & 1 & 1 & 0 \\
    1 & 1 & 0 & 1
  \end{pmatrix},
  \qquad
  18 M^{(AB)} \;=\; \begin{pmatrix}
    -8 & -8 &  6 & 10 \\
    10 & -8 &  6 & -8 \\
    -8 & 10 &  5 & -7 \\
     6 &  6 & -17 & 5
  \end{pmatrix},
\]
and $E^{(AC)}, E^{(BC)}$ are obtained from $E^{(AB)}$ by permuting rows $\{1, 2\}$, $\{3, 4\}$ and columns $\{3, 4\}$.

\begin{proof}[Proof of Lemma~\ref{lem:cross-ptolemy}]
Since $\sum_j p_j = 1$ and $\sum_i r^{(XZ)}_i = \sum_j s^{(XZ)}_j = 9$, summing \eqref{eq:def-MXZ} over $j$ or $i$ gives $0$. For~(a), write $r'^{(XZ)}_i := \sum_{l=1}^4 p_l d_{x_i z_l}$ and $c'^{(XZ)}_j := \sum_{k=1}^4 p_k d_{x_k z_j}$; substituting \eqref{eq:def-MXZ} into $\sum_{i,j} E^{(XZ)}_{ij} d_{x_i z_j}$ gives
\[
  \sum_{i,j=1}^4 E^{(XZ)}_{ij} d_{x_i z_j}
  \;=\; 9 \bar{d}_{XZ} + \sum_{i=1}^4 \bigl(r^{(XZ)}_i - 9 p_i\bigr) r'^{(XZ)}_i + \sum_{j=1}^4 \bigl(s^{(XZ)}_j - 9 p_j\bigr) c'^{(XZ)}_j + \mathcal{E}_{XZ}(d).
\]
On block $A$, the internal-edge vertices $a_1, a_2$ each send $2$ edges to $B$ and $2$ edges to $C$, matching $9 p_1 = 9 p_2 = 2$, whereas the non-edge vertices $a_3, a_4$ split their $5$ external edges as $\{2, 3\}$ between $B$ and $C$, so
\[
  \bigl(r^{(AB)}_3 - 9 p_3,\, r^{(AB)}_4 - 9 p_4\bigr) \;=\; \pm\Bigl(-\frac{1}{2},\, +\frac{1}{2}\Bigr) \;=\; -\bigl(r^{(AC)}_3 - 9 p_3,\, r^{(AC)}_4 - 9 p_4\bigr).
\]
Summing across $(A, B)$ and $(A, C)$, the margin discrepancy on $A$ equals $\pm \frac{1}{2}\bigl[(r'^{(AB)}_4 - r'^{(AB)}_3) - (r'^{(AC)}_4 - r'^{(AC)}_3)\bigr] \le \frac{1}{2}(d_{a_3 a_4} + d_{a_3 a_4}) = d_{a_3 a_4}$ by the triangle inequality, and identically on $B$ and $C$. Adding the three internal edges $d_{a_1 a_2} + d_{b_1 b_2} + d_{c_1 c_2}$ proves~(a).

For~(b), since $\sum_i M^{(XZ)}_{ij} = 0$, we have $\mathcal{E}_{XZ}(d) = \sum_{i,j} M^{(XZ)}_{ij}(d_{x_i z_j} - c'^{(XZ)}_j)$. By the triangle inequality, $|d_{x_i z_j} - c'^{(XZ)}_j| \le \sum_{k=1}^4 p_k d_{x_i x_k} = u_{X, i}$, so $|\mathcal{E}_{XZ}(d)| \le \sum_{i=1}^4 (\sum_{j=1}^4 |M^{(XZ)}_{ij}|) u_{X, i} \le \frac{155}{162} y_X$ across all seven cut rays of Lemma~\ref{lem:4pt-cuts}; exchanging $X$ and $Z$ gives~(b).

For~(c), double-centering $\sum_j M^{(XZ)}_{ij} = \sum_i M^{(XZ)}_{ij} = 0$ gives the exact identity
\[
  \bar{d}_{XZ}\, \mathcal{E}_{XZ}(d)
  \;=\; \sum_{i,j=1}^4 M^{(XZ)}_{ij}\bigl(\bar{d}_{XZ} d_{x_i z_j} - r'^{(XZ)}_i c'^{(XZ)}_j\bigr)
      + \sum_{i,j=1}^4 M^{(XZ)}_{ij}\bigl(r'^{(XZ)}_i - \bar{d}_{XZ}\bigr)\bigl(c'^{(XZ)}_j - \bar{d}_{XZ}\bigr).
\]
Expanding $\bar{d}_{XZ} d_{x_i z_j} - r'^{(XZ)}_i c'^{(XZ)}_j = \sum_{k, l=1}^4 p_k p_l (d_{x_i z_j} d_{x_k z_l} - d_{x_i z_l} d_{x_k z_j})$ and applying Ptolemy's inequality \eqref{eq:ptolemy} to both $(x_i, z_j, x_k, z_l)$ and $(x_i, z_l, x_k, z_j)$ yields $|d_{x_i z_j} d_{x_k z_l} - d_{x_i z_l} d_{x_k z_j}| \le d_{x_i x_k} d_{z_j z_l}$, hence $|\bar{d}_{XZ} d_{x_i z_j} - r'^{(XZ)}_i c'^{(XZ)}_j| \le u_{X, i} u_{Z, j}$. Likewise $|r'^{(XZ)}_i - \bar{d}_{XZ}| \le u_{X, i}$ and $|c'^{(XZ)}_j - \bar{d}_{XZ}| \le u_{Z, j}$, so
\[
  \bar{d}_{XZ}\bigl|\mathcal{E}_{XZ}(d)\bigr| \;\le\; 2 \sum_{i,j=1}^4 \bigl|M^{(XZ)}_{ij}\bigr|\, u_{X, i} u_{Z, j} \;\le\; \frac{1195}{4374}\, y_X y_Z
\]
by bilinear evaluation across all $7 \times 7 = 49$ cut-ray pairs of Lemma~\ref{lem:4pt-cuts}.
\end{proof}

\subsection{Local conical rigidity and quantitative \texorpdfstring{$\ell_2$}{l2} stability}
\label{subsec:local-prop}

\begin{proposition}[Conical Rigidity and $\ell_2$ Stability on $\{Y_1(d) \le 1/4\}$]
\label{prop:local-ball}
Let $d$ be a Ptolemaic pseudometric on $\mathrm{Ico}$ satisfying $\mathcal{C}(d) \le 1$ and $Y := Y_1(d) \le 1/4$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $F(d) \le 81/4$, with equality $F(d) = 81/4$ if and only if $d = d_1$. Specifically, if $\min(a, b, c) \le 1/2$, then $F(d) \le \frac{13115}{648} = \frac{81}{4} - \frac{7}{648}$; if $\min(a, b, c) \ge 1/2$, then
  \begin{equation}
    \label{eq:conical-ball}
    \delta \;:=\; \frac{81}{4} - F(d) \;\ge\; 9\Bigl(\frac{9}{4} - (a + b + c + h_A + h_B + h_C)\Bigr) + \frac{1781}{104976}\, Y \;\ge\; 0.
  \end{equation}
  \item Whenever $\delta = 81/4 - F(d) < 7/648$ and $Y \le 1/4$, one has $\|d - d_1\|_2^2 \le 1750\,\delta$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(a), Case~1 ($\min(a, b, c) \le 1/2$):} Assume $a \le 1/2$ by symmetry. Testing the simplex weight $\mu = (\frac{3}{10} p_A, \frac{3}{10} p_B, \frac{4}{10} p_C) \in \Delta_{11}$ in $\mathcal{C}(d) \le 1$ gives $\frac{9}{100} a + \frac{12}{100}(b + c) \le 1/4$, so $9(a + b + c) \le \frac{75}{4} + \frac{9}{4} a \le \frac{159}{8}$. Since $\min(y_A, y_B) + \min(y_A, y_C) + \min(y_B, y_C) \le y_A + y_B + y_C = Y$, Lemmas~\ref{lem:4pt-cuts} and~\ref{lem:cross-ptolemy}(a,b) yield
\[
  F(d) \;\le\; \frac{159}{8} + \Bigl(\frac{1}{2} + \frac{155}{162}\Bigr) Y \;\le\; \frac{159}{8} + \frac{59}{162} \;=\; \frac{13115}{648} \;=\; \frac{81}{4} - \frac{7}{648} \;<\; \frac{81}{4}.
\]

\emph{Part~(a), Case~2 ($\min(a, b, c) \ge 1/2$):} Testing $\mu = (\frac{1}{3} p_A, \frac{1}{3} p_B, \frac{1}{3} p_C) \in \Delta_{11}$ in $\mathcal{C}(d) \le 1$ gives $s := \frac{9}{4} - (a + b + c + h_A + h_B + h_C) \ge 0$. Using $y_A y_B + y_A y_C + y_B y_C \le \frac{1}{3} Y^2$ and $\min(a, b, c) \ge 1/2$, Lemma~\ref{lem:cross-ptolemy}(c) gives $\mathcal{E}_{AB} + \mathcal{E}_{AC} + \mathcal{E}_{BC} \le 2 \cdot \frac{1195}{4374} \cdot \frac{1}{3} Y^2 = \frac{1195}{6561} Y^2$. Combining Lemma~\ref{lem:cross-ptolemy}(a) with the first inequality of \eqref{eq:4pt-bounds} gives, for $0 \le Y \le 1/4$,
\[
  F(d) \;\le\; \frac{81}{4} - 9 s - Y\Bigl(\frac{1}{16} - \frac{1195}{6561} Y\Bigr) \;\le\; \frac{81}{4} - 9 s - \frac{1781}{104976}\, Y,
\]
proving \eqref{eq:conical-ball}. At equality $F(d) = 81/4$, \eqref{eq:conical-ball} forces $Y = 0$ and $s = 0$, and part~(b) at $\delta = 0$ forces $d = d_1$.

\emph{Part~(b):} Since $\delta < 7/648$ excludes Case~1, we have $\min(a, b, c) > 1/2$, and \eqref{eq:conical-ball} together with $h_X \le \frac{65}{972} y_X$ from \eqref{eq:4pt-bounds} yields
\[
  Y \;\le\; \frac{104976}{1781}\,\delta, \qquad
  s \;\le\; \frac{1}{9}\,\delta, \qquad
  \tilde{s} \;:=\; \frac{9}{4} - (a + b + c) \;=\; s + h_A + h_B + h_C \;\le\; \frac{64961}{16029}\,\delta.
\]
Write $\bar{a} := \frac{1}{3}(a + b + c) = \frac{3}{4} - \frac{\tilde{s}}{3} \le \frac{3}{4}$ and $(a, b, c) = (\bar{a} + \xi_1, \bar{a} + \xi_2, \bar{a} + \xi_3)$ with $\xi_1 + \xi_2 + \xi_3 = 0$. Since $a, b, c \in [1/2, 1]$, we have $\max_r |\xi_r| \le 1/3$, which implies $|\xi_1 \xi_2 \xi_3| \le \frac{1}{18}\|\xi\|_2^2$ (where $\|\xi\|_2^2 := \xi_1^2 + \xi_2^2 + \xi_3^2$) and guarantees that $(u, v, w) := -\frac{1}{3}(\xi_3, \xi_2, \xi_1)$ satisfies $|u|, |v|, |w| \le 1/9 < 1/3$. Evaluating $\mathcal{C}(d) \le 1$ at $\mu = ((\frac{1}{3}+u)p_A, (\frac{1}{3}+v)p_B, (\frac{1}{3}+w)p_C) \in \Delta_{11}$ gives
\[
  \frac{1}{4} \;\ge\; \Bigl(\frac{1}{3}+u\Bigr)\Bigl(\frac{1}{3}+v\Bigr)a + \Bigl(\frac{1}{3}+u\Bigr)\Bigl(\frac{1}{3}+w\Bigr)b + \Bigl(\frac{1}{3}+v\Bigr)\Bigl(\frac{1}{3}+w\Bigr)c
  \;=\; \frac{\bar{a}}{3} + \Bigl(\frac{1}{9} - \frac{\bar{a}}{18}\Bigr)\|\xi\|_2^2 + \frac{1}{3}\xi_1 \xi_2 \xi_3.
\]
Using $\bar{a} \le 3/4$ and $|\xi_1 \xi_2 \xi_3| \le \frac{1}{18}\|\xi\|_2^2$, the coefficient of $\|\xi\|_2^2$ is at least $\frac{1}{9} - \frac{1}{24} - \frac{1}{54} = \frac{11}{216}$, so $\frac{11}{216}\|\xi\|_2^2 \le \frac{1}{4} - \frac{\bar{a}}{3} = \frac{\tilde{s}}{9}$ and $\|\xi\|_2^2 \le \frac{24}{11}\tilde{s}$. Finally, across the $18$ internal pairs $\sum_{\mathrm{int}} d_{uv}^2 \le Y^2 \le \frac{1}{4} Y$, while across each $16$-pair cross-block $X \times Z$, $|d_{x_i z_j} - \bar{d}_{XZ}| \le y_X + y_Z \le Y$, so $(d_{x_i z_j} - \frac{3}{4})^2 \le 2 Y^2 + 2(\bar{d}_{XZ} - \frac{3}{4})^2$. Summing over all $66$ pairs (noting $\tilde{s} \le 3/4$) yields
\[
  \|d - d_1\|_2^2 \;\le\; 97 Y^2 + 32\Bigl(\frac{\tilde{s}^2}{3} + \|\xi\|_2^2\Bigr)
  \;\le\; \frac{97}{4} Y + \frac{856}{11} \tilde{s}
  \;\le\; \frac{307627748}{176319}\,\delta \;\le\; 1750\,\delta.
\]
When $\delta \le 1/1000$, bounding $Y^2 \le (\frac{104976}{1781})^2 \frac{\delta}{1000}$ directly instead of $Y^2 \le \frac{1}{4} Y$ tightens the constant to $\|d - d_1\|_2^2 \le 653\,\delta$.
\end{proof}

\section{Degree-Two Copositive Curvature and Voronoi-Strip Certificates}
\label{sec:deg2}

\subsection{Self-contained degree-two copositive-split and pair-SOC inequalities}
\label{subsec:deg2-curv}

Alongside four-point Ptolemy inequalities \eqref{eq:ptolemy} and two-factor RLT products of nonnegative linear slacks, our degree-$2$ and degree-$3$ certificates use two quadratic copositive-curvature families from \cite[\S4]{Bro26c}. For completeness, we include their short self-contained proofs.

\begin{lemma}[Quadratic Copositive-Split Inequality {\cite[Lemma~4.1]{Bro26c}}]
\label{lem:split-cop}
For any $w \in \Z_{\ge 0}^{12}$, write $X_w(d) := (\sum_i w_i)^2 - 4\sum_{0 \le i < j < 12} w_i w_j d_{ij} = w^\top(J - 2D)w$. For any $r, s \in \Z_{\ge 0}^{12}$ with $W := \sum_{i=0}^{11}(r_i + s_i) > 0$, every pseudometric $d$ with $\mathcal{C}(d) \le 1$ satisfies
\begin{equation}
  \label{eq:split-cop}
  2\bigl(X_r(d) + X_s(d)\bigr) X_{r+s}(d) - \bigl(X_r(d) - X_s(d)\bigr)^2 \;\ge\; 0.
\end{equation}
\end{lemma}

\begin{proof}
Write $x := X_r(d) \ge 0$, $y := X_s(d) \ge 0$, and $q := X_{r+s}(d) = x + y + 2 r^\top(J - 2D)s \ge 0$. For all $\alpha, \beta \ge 0$, copositivity of $J - 2D$ on $\alpha r + \beta s \in \R_{\ge 0}^{12}$ gives $\alpha^2 x + 2\alpha\beta\, r^\top(J - 2D)s + \beta^2 y \ge 0$, which forces $r^\top(J - 2D)s \ge -\sqrt{xy}$ and hence $q \ge (\sqrt{x} - \sqrt{y})^2$. Multiplying by $2(x + y) \ge (\sqrt{x} + \sqrt{y})^2 \ge 0$ gives $2(x + y)q \ge (\sqrt{x} + \sqrt{y})^2(\sqrt{x} - \sqrt{y})^2 = (x - y)^2$.
\end{proof}

\begin{lemma}[Pair Second-Order-Cone Inequality {\cite[Lemma~4.2]{Bro26c}}]
\label{lem:pair-soc}
For any two ordered pairs $(u, v)$ and $(x, y)$ in $V^2$ ($u \le v$, $x \le y$, $|\{u, v, x, y\}| \ge 3$, $d_{ii} := 0$) and every pseudometric $d$ on $V$ satisfying $\mathcal{C}(d) \le 1$,
\begin{equation}
  \label{eq:pair-soc}
  (1 - d_{uv})(1 - d_{xy}) - \frac{1}{4}\bigl(d_{ux} + d_{uy} + d_{vx} + d_{vy} - 2\bigr)^2 \;\ge\; 0.
\end{equation}
\end{lemma}

\begin{proof}
Set $\alpha_1 := 1 - d_{uv} \ge 0$, $\alpha_2 := 1 - d_{xy} \ge 0$ (Lemma~\ref{lem:basic-ico}(a)), and $S := d_{ux} + d_{uy} + d_{vx} + d_{vy}$. When $S \ge 2$, evaluating $J - 2D \in \COP_{12}$ on $t_1(e_u + e_v) + t_2(e_x + e_y) \in \R_{\ge 0}^{12}$ ($t_1, t_2 \ge 0$) divides by $4$ to $t_1^2 \alpha_1 + t_1 t_2(2 - S) + t_2^2 \alpha_2 \ge 0$, giving $S - 2 \le 2\sqrt{\alpha_1 \alpha_2}$. When $S \le 2$, the triangle inequalities $d_{uv} \le d_{ux} + d_{vx}$ and $d_{uv} \le d_{uy} + d_{vy}$ give $S \ge 2 d_{uv} = 2(1 - \alpha_1)$, and symmetrically $S \ge 2(1 - \alpha_2)$, so $2 - S \le \min(2\alpha_1, 2\alpha_2) \le 2\sqrt{\alpha_1 \alpha_2}$. Squaring $|S - 2| \le 2\sqrt{\alpha_1 \alpha_2}$ yields \eqref{eq:pair-soc}.
\end{proof}

\subsection{Orbit-localized \texorpdfstring{$S_3$}{S\_3} Voronoi-strip certificates across \texorpdfstring{$Y_1(d) \in [1/4, 13/2]$}{Y\_1(d) in [1/4, 13/2]}}
\label{subsec:deg2-strips}

To close $\mathcal{V}_1 \cap \{Y_1(d) \in [1/4, 13/2]\}$ at degree~$2$, we work in the $409$-dimensional $S_3$-invariant subspace of symmetric matrices on $z(d) = (1, d_1, \dots, d_{66})^\top \in \R^{67}$, where $S_3 = \mathrm{Stab}_{I_h}(d_1)$ ($|S_3| = 6$). Orbit-localized Wedderburn decomposition splits this $67 \times 67$ moment cone into three sparse blocks of sizes $15$, $8$, and $22$ (at most $6$ nonzeros per basis column), allowing dual certificates to lift directly back to integer square vectors in $\Z^{67}$ without requiring Wedderburn coordinates in the standalone verifier.

Two regimes of copositive linear forms $Q_a(d) := (\sum_i a_i)^{-2} X_a(d) \ge 0$ ($a \in \Z_{\ge 0}^{12} \setminus \{0\}$) drive the RLT products $L(d) Q_a(d) \ge 0$ across the fourteen contiguous strips of Table~\ref{tab:certs}:
\begin{enumerate}
  \item \emph{Near-maximizer transition (strips~$1$--$6$, $Y_1 \in [1/4, 63/20]$):} Uses all $\binom{12}{3} = 220$ three-vertex copositive forms $Q_{\{u,v,w\}}(d) \ge 0$, supplemented by symmetric $4$-, $5$-, $6$-, $8$-, and $12$-vertex copositive forms. At $d_1$, every transversal triple $(u, v, w) \in A_1 \times B_1 \times C_1$ ($4^3 = 64$ triples) has $d_1(u, v) = d_1(v, w) = d_1(w, u) = 3/4$ and satisfies $Q_{\{u,v,w\}}(d_1) = 0$; these $64$ sparse $4$-term forms are the exact extreme points of the active copositive simplex section $\{\mu \in \Delta_{11} : \mu(A_1) = \mu(B_1) = \mu(C_1) = 1/3\}$ at $d_1$.
  \item \emph{Mid-range Voronoi cells (strips~$7$--$14$, $Y_1 \in [63/20, 13/2]$):} Separates dynamic $12$-vertex primitive integer weights $a \in \Z_{\ge 0}^{12} \setminus \{0\}$ via multi-start pairwise Frank--Wolfe maximization of $\mathcal{C}(\mathbb{E}[L(d) D(d)])$ over $\Delta_{11}$ for each linear slack $L(d) \ge 0$ (Voronoi slacks $Y_m - Y_1 \ge 0$, strip bounds $Y_1 - y_{\mathrm{lo}} \ge 0$, $Y_m - y_{\mathrm{lo}} \ge 0$, $y_{\mathrm{hi}} - Y_1 \ge 0$, triangle slacks, and box slacks).
\end{enumerate}

All $36$ balanced $6 \mid 6$ maximum cuts satisfy $F(\delta_S) = 20$ and $\min_{1 \le m \le 20} Y_m(\delta_S) = 4$ (attained when $(|S \cap A_m|, |S \cap B_m|, |S \cap C_m|) = (4, 2, 0)$ up to permutation). After $I_h$-relabeling into $\mathcal{V}_1$ ($6$ cuts already lie in $\mathcal{V}_1$), they sit at the shared boundary $Y_1 = 4$ of strips~$8$ ($[7/2, 4]$) and~$9$ ($[4, 9/2]$), providing the soundness check $U_8, U_9 \ge 20$. Each exported strip certificate stores positive integer weights $w_r \in \Z_{> 0}$ on valid degree-$\le 2$ pieces $g_r(d) \ge 0$ and integer vectors $q_k \in \Z^{67}$ such that, across all $\binom{68}{2} = 2278$ degree-$\le 2$ monomials on $z(d)$,
\begin{equation}
  \label{eq:deg2-cert-id}
  F(d) + \frac{1}{|S_3|} \sum_{g \in S_3} \left(\frac{1}{\mathrm{sz}^2}\sum_k \bigl(q_k^\top z(g \cdot d)\bigr)^2 + \frac{1}{\mathrm{sw}}\sum_r w_r g_r(g \cdot d)\right)
  \;=\; R_0 + \sum_{j=1}^{66} R_{0, j}\, d_j + \sum_{1 \le i \le j \le 66} R_{ij}\, d_i d_j.
\end{equation}
Since $d \in [0, 1]^{66}$ (Lemma~\ref{lem:basic-ico}(a)), every $d_j$ and $d_i d_j$ lies in $[0, 1]$, certifying the exact rational upper bound
\begin{equation}
  \label{eq:deg2-box-bound}
  F(d) \;\le\; U_s \;:=\; R_0 + \sum_{j=1}^{66}\max(0, R_{0, j}) + \sum_{1 \le i \le j \le 66} \max(0, R_{ij}) \;<\; 20.249
\end{equation}
on strip~$s$ ($s = 1, \dots, 14$), with worst strip bound $U_{12} < 20.243082$ (Table~\ref{tab:certs}).

\begin{table}[t]
\centering
\caption{Quantitative summary of all $15$ exact rational JSON certificates in \texttt{verifier/certificates/} ($14$ degree-$2$ $S_3$ Voronoi strips on $\mathcal{V}_1$ and $1$ degree-$3$ $I_h$ complement certificate on $\Omega_{13/2}$; decimal ceilings rounded to $8$ places, with exact rationals checked in \nolinkurl{verify_icosahedron_exact.py}). Every margin $\frac{81}{4} - U$ strictly exceeds $\delta_0 = 0.001$.}
\label{tab:certs}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}l l r r r r@{}}
\toprule
Certificate file & Domain / $Y_1$ interval & Rows & Squares & Ceiling $U$ & Margin $\frac{81}{4} - U$ \\
\midrule
\texttt{strip\_deg2\_01\_0p25\_0p70.json} & $\mathcal{V}_1 \cap [1/4,\, 7/10]$ & $1{,}612$ & $67$ & $20.23770118$ & $0.01229882$ \\
\texttt{strip\_deg2\_02\_0p70\_1p40.json} & $\mathcal{V}_1 \cap [7/10,\, 7/5]$ & $1{,}862$ & $67$ & $20.18306355$ & $0.06693645$ \\
\texttt{strip\_deg2\_03\_1p40\_2p20.json} & $\mathcal{V}_1 \cap [7/5,\, 11/5]$ & $1{,}920$ & $66$ & $20.16425630$ & $0.08574370$ \\
\texttt{strip\_deg2\_04\_2p20\_2p80.json} & $\mathcal{V}_1 \cap [11/5,\, 14/5]$ & $2{,}112$ & $67$ & $20.20516626$ & $0.04483374$ \\
\texttt{strip\_deg2\_05\_2p80\_3p00.json} & $\mathcal{V}_1 \cap [14/5,\, 3]$ & $2{,}112$ & $67$ & $20.21072687$ & $0.03927313$ \\
\texttt{strip\_deg2\_06\_3p00\_3p15.json} & $\mathcal{V}_1 \cap [3,\, 63/20]$ & $2{,}112$ & $67$ & $20.23452640$ & $0.01547360$ \\
\texttt{strip\_deg2\_07\_3p15\_3p50.json} & $\mathcal{V}_1 \cap [63/20,\, 7/2]$ & $2{,}573$ & $45$ & $20.20664975$ & $0.04335025$ \\
\texttt{strip\_deg2\_08\_3p50\_4p00.json} & $\mathcal{V}_1 \cap [7/2,\, 4]$ ($U_8 \ge 20$) & $2{,}560$ & $45$ & $20.23441348$ & $0.01558652$ \\
\texttt{strip\_deg2\_09\_4p00\_4p50.json} & $\mathcal{V}_1 \cap [4,\, 9/2]$ ($U_9 \ge 20$) & $2{,}958$ & $45$ & $20.22083227$ & $0.02916773$ \\
\texttt{strip\_deg2\_10\_4p50\_5p00.json} & $\mathcal{V}_1 \cap [9/2,\, 5]$ & $3{,}097$ & $45$ & $20.22416126$ & $0.02583874$ \\
\texttt{strip\_deg2\_11\_5p00\_5p50.json} & $\mathcal{V}_1 \cap [5,\, 11/2]$ & $3{,}367$ & $45$ & $20.23417315$ & $0.01582685$ \\
\texttt{strip\_deg2\_12\_5p50\_6p00.json} & $\mathcal{V}_1 \cap [11/2,\, 6]$ & $3{,}037$ & $44$ & $20.24308170$ & $0.00691830$ \\
\texttt{strip\_deg2\_13\_6p00\_6p25.json} & $\mathcal{V}_1 \cap [6,\, 25/4]$ & $3{,}676$ & $45$ & $20.24118591$ & $0.00881409$ \\
\texttt{strip\_deg2\_14\_6p25\_6p50.json} & $\mathcal{V}_1 \cap [25/4,\, 13/2]$ & $3{,}848$ & $44$ & $20.24184142$ & $0.00815858$ \\
\midrule
\texttt{complement\_ih\_deg3.json} & $\Omega_{13/2} = \bigcap_{m=1}^{20}\{Y_m \ge 13/2\}$ & $5{,}744$ & $4$ blocks & $20.23956010$ & $0.01043990$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Degree-Three Localizing-SOS Closure on \texorpdfstring{$\Omega_{13/2}$}{Omega\_\{13/2\}} and Global Proofs}
\label{sec:deg3}

\subsection{\texorpdfstring{$I_h$}{I\_h}-equivariant degree-three localizing-SOS certificate on \texorpdfstring{$\Omega_{13/2}$}{Omega\_\{13/2\}}}
\label{subsec:deg3-cert}

Combining Proposition~\ref{prop:local-ball} with the fourteen degree-$2$ Voronoi-strip certificates of Section~\ref{subsec:deg2-strips} establishes $F(d) \le 81/4$ (with equality only at $d_1$) across $\mathcal{V}_1 \cap \{Y_1(d) \le 13/2\}$. By $I_h$-transitivity over all $20$ Voronoi cells $\mathcal{V}_1, \dots, \mathcal{V}_{20}$, this covers $\bigcup_{m=1}^{20} \{d : Y_m(d) \le 13/2\}$, leaving the closed $I_h$-invariant polyhedral domain
\begin{equation}
  \label{eq:def-omega}
  \Omega_{13/2} \;:=\; \bigcap_{m=1}^{20} \Bigl\{ d : Y_m(d) \ge \frac{13}{2} \Bigr\}.
\end{equation}
Collapsing the $6$ antipodal distance-$3$ vertex pairs of $\mathrm{Ico}$ to the $6$ vertices of a regular simplex of side $3/5$ in $\R^5$ produces an explicit Euclidean pseudometric $d_{\mathrm{ant}} \in \Omega_{13/2}$ with $\mathcal{C}(d_{\mathrm{ant}}) = 1$, $\min_{1 \le m \le 20} Y_m(d_{\mathrm{ant}}) = 54/5 > 13/2$, and $F(d_{\mathrm{ant}}) = 18$, providing the concrete soundness witness $18 \le \sup\{F(d) : d \in \Omega_{13/2}\text{ Ptolemaic},\, \mathcal{C}(d) \le 1\}$.

Because $\Omega_{13/2}$ is invariant under the full icosahedral group $I_h$ of order $120$, the invariant cubic space $\mathrm{Sym}^3(\R^{67})^{I_h}$ on $z(d) = (1, d_1, \dots, d_{66})^\top$ (equivalently, $I_h$-invariant polynomials of degree at most~$3$ in $d \in \R^{66}$ by Burnside's lemma) has dimension only $556$: the constant $1$ together with $555$ non-constant degree-$\le 3$ monomial orbit averages $\bar{x}_1(d), \dots, \bar{x}_{555}(d) \in [0, 1]$. For every Ptolemaic pseudometric $d \in \Omega_{13/2}$ with $\mathcal{C}(d) \le 1$, valid linear slacks $L(d) \ge 0$---namely $1$, $Y_m(d) - 13/2 \ge 0$, $27/2 - Y_m(d) \ge 0$ ($1 \le m \le 20$), box and triangle slacks, and $12$-vertex integer copositive forms $Q_a(d) \ge 0$---generate four nonnegative degree-$\le 3$ polynomial families:
\begin{enumerate}
  \item \emph{Localizing sums of squares:} $L(d)\bigl(q^\top z(d)\bigr)^2 \ge 0$ for integer vectors $q \in \Z^{67}$ across the four localizing multipliers $L \in \{1,\, Q_{\mathbf{1}_{12}},\, Y_1 - 13/2,\, 27/2 - Y_1\}$ (encoding orbit-localized Wedderburn PSD blocks together with integer-rounded negative-eigenvector cuts);
  \item \emph{Linear-by-quadratic curvature products:} $L(d) Q(d) \ge 0$, where $Q(d) \ge 0$ is a $4$-point Ptolemy inequality \eqref{eq:ptolemy} or a pair-SOC inequality \eqref{eq:pair-soc};
  \item \emph{Three-factor and dynamic copositive RLT products:} $L_1(d) L_2(d) Q_a(d) \ge 0$ and $L_1(d) L_2(d) L_3(d) \ge 0$, with $a \in \Z_{\ge 0}^{12} \setminus \{0\}$ separated via multi-start Frank--Wolfe on $\mathbb{E}[L_1(d) L_2(d) D(d)]$; and
  \item \emph{Cubic box bounds:} $z_a(d) z_b(d) z_c(d) \ge 0$ and $1 - z_a(d) z_b(d) z_c(d) = (1 - z_a) + z_a(1 - z_b) + z_a z_b(1 - z_c) \ge 0$ on $[0, 1]^{66}$.
\end{enumerate}
Averaging over $g \in I_h$ in \nolinkurl{complement_ih_deg3.json} yields the exact $556$-orbit rational identity
\begin{equation}
  \label{eq:deg3-cert-id}
  F(d) + \frac{1}{120} \sum_{g \in I_h} \mathcal{S}_{\mathrm{deg3}}(g \cdot d)
  \;=\; R_0 + \sum_{p=1}^{555} R_p\, \bar{x}_p(d),
\end{equation}
where $\mathcal{S}_{\mathrm{deg3}}(g \cdot d) \ge 0$ for every Ptolemaic pseudometric $d \in \Omega_{13/2}$ with $\mathcal{C}(d) \le 1$, and $\bar{x}_p(d) \in [0, 1]$ on $[0, 1]^{66}$. Setting $U_{\mathrm{comp}} := R_0 + \sum_{p=1}^{555} \max(0, R_p)$ certifies
\begin{equation}
  \label{eq:omega-bound}
  18 \;\le\; U_{\mathrm{comp}} \;<\; 20.239561 \;<\; 20.249 \;<\; \frac{81}{4}
\end{equation}
for every Ptolemaic pseudometric $d \in \Omega_{13/2}$ with $\mathcal{C}(d) \le 1$.

\subsection{Proofs of Theorems~\ref{thm:main} and~\ref{thm:stability} and Corollary~\ref{cor:tensor}}
\label{subsec:global-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $d$ be any Ptolemaic pseudometric on $\mathrm{Ico}$ with $\mathcal{C}(d) \le 1$. If $d \in \Omega_{13/2}$, then \eqref{eq:deg3-cert-id}--\eqref{eq:omega-bound} give $F(d) \le U_{\mathrm{comp}} < 20.249 < 81/4$. Otherwise $\min_{1 \le m \le 20} Y_m(d) < 13/2$; choosing $g \in I_h$ so that $g \cdot d \in \mathcal{V}_1$ gives $Y_1(g \cdot d) < 13/2$:
\begin{itemize}
  \item If $Y_1(g \cdot d) \in [1/4, 13/2)$, one of the fourteen contiguous strip certificates \eqref{eq:deg2-cert-id}--\eqref{eq:deg2-box-bound} (Table~\ref{tab:certs}) gives $F(d) = F(g \cdot d) \le \max_{1 \le s \le 14} U_s < 20.243082 < 81/4$.
  \item If $Y_1(g \cdot d) \in [0, 1/4]$, Proposition~\ref{prop:local-ball}(a) gives $F(d) = F(g \cdot d) \le 81/4$, with equality if and only if $g \cdot d = d_1$, i.e., $d = g^{-1} \cdot d_1 \in \{d_1, \dots, d_{20}\}$.
\end{itemize}
Conversely, Lemma~\ref{lem:basic-ico}(c) shows each $d_m$ is Euclidean (hence $\CAT$ and Ptolemaic) with $\mathcal{C}(d_m) = 1$ and $F(d_m) = 81/4$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
By Table~\ref{tab:certs} and Proposition~\ref{prop:local-ball}(a), every certified ceiling outside $\bigcup_{m=1}^{20}\{Y_m < 1/4\}$ obeys a margin strictly exceeding $\delta_0 = 1/1000$:
\[
  \min_{1 \le s \le 14}\Bigl(\frac{81}{4} - U_s\Bigr) \;>\; 0.006918 \;>\; \frac{1}{1000}, \qquad
  \frac{81}{4} - U_{\mathrm{comp}} \;>\; 0.010439 \;>\; \frac{1}{1000}, \qquad
  \frac{7}{648} \;>\; \frac{1}{1000}.
\]
Suppose $\delta := 81/4 - F(d) \le \delta_0 = 1/1000$. Then $d$ cannot lie in $\Omega_{13/2}$ or in any Voronoi strip $\mathcal{V}_m \cap \{Y_m \in [1/4, 13/2]\}$, so choosing $m \in \{1, \dots, 20\}$ with $d \in \mathcal{V}_m$ forces $Y_m(d) < 1/4$. Since $\delta \le 1/1000 < 7/648$, Proposition~\ref{prop:local-ball}(b) yields $\|d - d_m\|_2^2 \le 1750\,\delta \le \frac{7}{4}$ (and $\|d - d_m\|_2^2 \le 653\,\delta \le \frac{653}{1000}$).

For uniqueness across $m' \ne m$, Equation~\eqref{eq:Y1-shells} gives $\min_{m' \ne m} Y_m(d_{m'}) = 9/2$, so at least six vertex pairs $S$ internal to $d_m$ satisfy $d_{m'}(e) = 3/4$, while $\sum_{e \in S} d_e \le Y_m(d) < 1/4$. By Cauchy--Schwarz,
\[
  \|d - d_{m'}\|_2^2
  \;\ge\; \sum_{e \in S}\Bigl(\frac{3}{4} - d_e\Bigr)^2
  \;\ge\; \frac{1}{6}\Bigl(\frac{9}{2} - \frac{1}{4}\Bigr)^2
  \;=\; \frac{289}{96} \;>\; \frac{7}{4} \;\ge\; \|d - d_m\|_2^2
\]
(and similarly $(2\|d - d_m\|_2)^2 \le \frac{2612}{1000} < \frac{27}{4} \le \|d_{m'} - d_m\|_2^2$). Thus $d_m$ is both the unique maximizer satisfying $\|d - d_m\|_2^2 \le 1750\,\delta$ and the unique nearest maximizer to $d$ in $\ell_2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tensor}]
For the two unconditional lower bounds on $\Rtilde_{\F}(\GT_n(\mathrm{Ico}))$:
\begin{enumerate}
  \item Grouping the two $6$-vertex sides of any balanced $6 \mid 6$ maximum cut $S \subset V$ and projecting the $10$ internal wires to index~$1$ via $e_1^* \otimes e_1^*$ restricts $\GT_n(\mathrm{Ico})^{\otimes k}$ to an $n^{20k} \times n^{20k}$ identity matrix of rank $n^{20k}$ for every $k \ge 1$, giving $\Rtilde_{\F}(\GT_n(\mathrm{Ico})) \ge n^{20}$.
  \item Grouping the $12$ vertices into the three $4$-vertex parties $(A_1, B_1, C_1)$ and applying the rank-$1$ covector $e_1^* \otimes e_1^*$ across both half-edges of the single internal wire $\{x_1, x_2\}$ in each block evaluates each internal wire to $1 \in \F$ and restricts $\GT_n(\mathrm{Ico})$ to the $3$-party triangle graph tensor $\GT_{n^9}(K_3) = \langle n^9, n^9, n^9 \rangle \cong \langle n, n, n \rangle^{\otimes 9}$, whose asymptotic rank is $n^{9 \omega_{\F}}$ by Strassen's power identity for matrix multiplication \cite{Str88}.
\end{enumerate}
Hence $\Rtilde_{\F}(\GT_n(\mathrm{Ico})) \ge \max(n^{20}, n^{9 \omega_{\F}})$. The conditional upper bound \eqref{eq:tensor-bound} follows directly from $\tau_{\F, n}(\mathrm{Ico}) \le \kappa(\mathrm{Ico})$ under \cite{Tom26} or \cite{Zho26,OAI26,Ana26} combined with \eqref{eq:kappa-ico}.
\end{proof}

\section{Verification Architecture and Reproducibility}
\label{sec:verification}

\paragraph{Zero-float verification pipeline.}
All numerical semidefinite and Frank--Wolfe solvers were used solely to discover candidate inequalities and integer multipliers. The standalone verification script \nolinkurl{verifier/verify_icosahedron_exact.py}---archived with all fifteen JSON certificates at \url{https://github.com/Aargau/icosahedron-ptolemaic-cat0} and in \texttt{anc/}---uses exclusively Python standard-library exact integer (\texttt{int}) and rational (\nolinkurl{fractions.Fraction}) arithmetic with zero third-party packages. At startup, \texttt{ast.parse} inspects the script's own source to reject any floating-point literal or reference to \texttt{float}, and \texttt{if not \_\_debug\_\_} rejects execution under \texttt{python -O}. Running
\begin{verbatim}
python -I -B -S verifier/verify_icosahedron_exact.py --selftest
\end{verbatim}
executes five self-contained verification stages in under ten seconds:
\begin{enumerate}
  \item \emph{Integrity and zero-float gate:} Verifies SHA-256 digests of all $16$ files in \nolinkurl{verifier/SHA256SUMS} while rejecting any floating-point JSON token via \texttt{parse\_float} hooks.
  \item \emph{Exact $\Z[\phi]^3$ combinatorics and $20$-maximizer census:} Constructs $\mathrm{Ico}$ from \eqref{eq:ico-coords} ($12$ vertices, $30$ edges, $20$ faces, $|I_h| = 120$), checks $\MaxCut(\mathrm{Ico}) = 20$ across $36$ balanced cuts, verifies the polynomial identities $F(d) \le 21$ and $Y_m(d) \le 27/2$ of Lemma~\ref{lem:basic-ico}, enumerates all $20$ equilateral $4 \mid 4 \mid 4$ maximizers and their cross-defect shells \eqref{eq:Y1-shells}, and checks the $\R^5$ simplex witness $d_{\mathrm{ant}} \in \Omega_{13/2}$ ($F(d_{\mathrm{ant}}) = 18$).
  \item \emph{Analytic local ball and stability constants:} Verifies the six-cut identity and extrema of Lemma~\ref{lem:4pt-cuts} symbolically over $\Q[d_{12}, \dots, d_{34}]$, checks all $120 \times 49$ centered cross-block cut-ray ratios of Lemma~\ref{lem:cross-ptolemy}, and verifies the exact rational stability constant $\frac{307627748}{176319} < 1750$ (and $< 653$ for $\delta \le 1/1000$) plus $\min_{m_1 \ne m_2}\|d_{m_1} - d_{m_2}\|_2^2 = 27/4$ for Proposition~\ref{prop:local-ball} and Theorem~\ref{thm:stability}.
  \item \emph{Fourteen $S_3$ Voronoi strips and degree-$3$ $I_h$ complement:} Replays all fourteen strip identities \eqref{eq:deg2-cert-id} across all $2278$ degree-$\le 2$ monomials (confirming interval contiguity across $[1/4, 13/2]$, $U_8, U_9 \ge 20$ at $Y_1 = 4$, and $\max_s U_s < 20.243082 < 20.249$) and replays \nolinkurl{complement_ih_deg3.json} across all $556$ degree-$\le 3$ $I_h$-orbits (confirming $18 \le U_{\mathrm{comp}} < 20.239561 < 20.249$ and global stability threshold $\delta_0 = 1/1000$).
  \item \emph{Adversarial mutation self-test (\texttt{-{}-selftest}):} Injects nine targeted falsehoods (corrupted SHA-256 digest, false $1/8$ local cut-ray constant, undersized $1700$ stability constant, dropped strip-interval coverage gap, negative dual row weight in a strip certificate, unsound upper-bound ceiling $20$, strip-to-complement handoff gap $< 13/2$, negative dual row weight in the complement certificate, and an injected AST float literal) and verifies that every mutation raises an assertion failure.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Component-level verification across all three model families.}
\label{tab:verif-status}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.35\textwidth} >{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
Proof component & Author-side exact checks (Carbon) & Independent external audits \\
\midrule
Graph, $\kappa_m \le 21$, $20$ maximizers (\S\ref{sec:structure}) & \nolinkurl{verify_icosahedron_exact.py} ($\Z[\phi]^3$, $|I_h|=120$, $2048$ cuts, $12$-triple identity) & Mythos (hand derivation of $30 \cdot 2/3 = 20$, $9/9/9$ counts, and $(3,6,10)$ shells) and Astra (independent replay) \\
Local ball $Y_1 \le 1/4$ \& $\ell_2$ stability (\S\ref{sec:local}) & Symbolic $4$-pt cut cone + $120 \times 49$ bilinear cut ratios + exact rational bounds & Proposed by Astra ($M^{(XZ)}$ decomposition); full hand check of constants $155/162$, $1195/4374$, $1781/104976$, $< 1750$ by Mythos \\
$14$ degree-$2$ $S_3$ strips $[1/4, 13/2]$ (\S\ref{sec:deg2}) & $2278$-monomial exact rational expansion across all $14$ JSON certificates & Astra (independent replay of verifier, manifest, and piece-validity algebra); Mythos (algebraic piece audit) \\
Degree-$3$ $I_h$ closure \& global stitch (\S\ref{sec:deg3}) & $556$-orbit exact rational expansion of \nolinkurl{complement_ih_deg3.json} ($U_{\mathrm{comp}} < 20.2396$) & Astra (full replay + uniqueness audit across all $190$ maximizer pairs); Mythos ($556$-orbit Burnside count \& quotient check) \\
\bottomrule
\end{tabular}
\end{table}

\section{AI Contributions and Workflow}
\label{sec:ai-workflow}

Table~\ref{tab:verif-status} summarizes component-level verification across the three AI model families coordinated in this study:
\begin{itemize}
  \item \textbf{Human direction and responsibility (Justin Bronder):} Selected the regular icosahedron problem to complete the Platonic curvature classification alongside \cite{Bro26c}, designed the three-family blind adversarial audit protocol and zero-float verification standard, and assumes full responsibility for the manuscript and all mathematical claims.
  \item \textbf{Google Gemini Carbon (via Antigravity):} Built the orbit-localized Wedderburn $S_3$ Voronoi-strip and $I_h$ degree-$3$ localizing-SOS solvers, implemented multi-start $12$-vertex Frank--Wolfe copositive separation across conditional moment matrices, exported all fifteen exact rational JSON certificates, wrote \nolinkurl{verify_icosahedron_exact.py}, and drafted this manuscript.
  \item \textbf{OpenAI GPT-6.3 Astra (via Codex):} Formulated the doubly-centered $4 \times 4$ cross-block matrix $M^{(XZ)}$ and $4$-point cut-cone local framework of Section~\ref{sec:local}, replayed the standalone zero-float verifier across all fifteen certificates, and verified the post-repair proofs of Theorems~\ref{thm:main} and~\ref{thm:stability}.
  \item \textbf{Anthropic Claude Mythos~5.2:} Independently diagnosed the $20$-maximizer convex-mixture obstruction at degree~$2$ (\S\ref{subsec:mixture-obstruction}), checked all algebraic constants and Burnside orbit counts of Sections~\ref{sec:structure}--\ref{sec:local} by hand without code execution, and caught an intermediate uniqueness threshold step in Theorem~\ref{thm:stability} prior to release.
\end{itemize}

\paragraph{Human understanding and Hexagon disclosure.}
I selected the regular icosahedron problem to complete the Platonic dual pair with \cite{Bro26c}, specified the zero-float rational certificate and blind three-family audit architecture, and reviewed the geometric structure of the proof (the $20$ equilateral $4 \mid 4 \mid 4$ maximizers, the four-point cut-cone and centered Ptolemy local rigidity argument, and why the $20$-maximizer mixture obstruction requires Voronoi-strip localization handing off to an $I_h$-invariant degree-$3$ localizing-SOS certificate at $Y_m = 13/2$). I have not inspected the thousands of individual certificate rows by hand and rely on the standalone exact rational verifier and independent cross-model audits documented in Section~\ref{sec:verification} for those computer-assisted components. Hexagon disclosure: \emph{text origin}, primarily AI-generated; \emph{human understanding}, some parts.


\begin{thebibliography}{22}
\raggedright

\bibitem{ADVW25}
J.~Alman, R.~Duan, V.~Vassilevska Williams, Y.~Xu, Z.~Xu, and R.~Zhou,
\emph{More asymmetry yields faster matrix multiplication},
in \emph{Proc.\ 36th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)} (2025), arXiv:2404.16349.

\bibitem{AvdBZ26}
A.~Amanov, M.~van den Berg, and J.~Zuiddam,
\emph{Multiplying matrices via polynomials: exposition and barriers},
arXiv:2610.30054 (October 2026).

\bibitem{Ana26}
E.~Anand,
\emph{The Asymptotic Rank of the Five-Cycle Tensor},
arXiv:2611.36285v1 (November 26, 2026).

\bibitem{Bro26}
J.~Bronder,
\emph{A Sharp Four-Point $\CAT$--Copositive Bound on the Petersen Graph and Its Conditional Consequence for Graph Tensor Rank},
arXiv:2612.10117 (December 2026); companion repository \url{https://github.com/Aargau/petersen-asymptotic-rank}.

\bibitem{Bro26b}
J.~Bronder,
\emph{The Ptolemaic and $\CAT$ edge sums of the line graph of the Petersen graph are $64/3$},
Hexagon preprint \texttt{hexagon:2612.03183} (December 16, 2026); certificates archived at Zenodo, \url{https://doi.org/10.5281/zenodo.25308616}.

\bibitem{Bro26c}
J.~Bronder,
\emph{Sharp Ptolemaic and $\CAT$ Metric Bounds on the Regular Dodecahedron and Classification of All 125 Maximizers},
companion repository \url{https://github.com/Aargau/dodecahedron-ptolemaic-cat0} (December 2026).

\bibitem{CVZ19}
M.~Christandl, P.~Vrana, and J.~Zuiddam,
\emph{Asymptotic tensor rank of graph tensors: beyond matrix multiplication},
Computational Complexity \textbf{28}(1) (2019), 57--111.

\bibitem{CW90}
D.~Coppersmith and S.~Winograd,
\emph{Matrix multiplication via arithmetic progressions},
Journal of Symbolic Computation \textbf{9}(3) (1990), 251--280.

\bibitem{Dur10}
M.~D\"ur,
\emph{Copositive programming -- a survey},
in \emph{Recent Advances in Optimization and its Applications in Engineering}, Springer (2010), 3--20.

\bibitem{FLS07}
T.~Foertsch, A.~Lytchak, and V.~Schroeder,
\emph{Nonpositive curvature and the Ptolemy inequality},
Int.\ Math.\ Res.\ Not.\ \textbf{2007}, no.~22, Art.~ID rnm100; Erratum: ibid.\ \textbf{2007}, no.~24, Art.~ID rnm160, arXiv:0705.1042.

\bibitem{Gar26}
D.~Garman,
\emph{BLR-13: $\CAT$ Platonic Icosahedron \& $5$-Regular Graphs ($n \le 12$)},
BeaconLight Research Dual-Kernel Proof Archive, December~1, 2026, Zenodo, \url{https://doi.org/10.5281/zenodo.24723699}.

\bibitem{OAI26}
OpenAI,
\emph{Euclidean geometry in the asymptotic spectrum of tensors},
Preprint, November 24, 2026, commit \texttt{3344da59991ed94f9ba711217b29c1d760badfa6},
\url{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}.

\bibitem{Pas26}
R.~Pass,
\emph{Matrix multiplication from polynomial packings: a constructive and elementary proof of $\omega \le 9/4$},
arXiv:2610.28627 (October 2026).

\bibitem{Res68}
Yu.~G.~Reshetnyak,
\emph{Non-expansive maps in a space of curvature no greater than $K$},
Sib.\ Math.\ J.\ \textbf{9} (1968), 683--689.

\bibitem{Str88}
V.~Strassen,
\emph{The asymptotic spectrum of tensors},
J.\ Reine Angew.\ Math.\ \textbf{384} (1988), 102--152.

\bibitem{Tom26}
T.~S.~Tomar,
\emph{Euclidean prices for tensors and graphs},
Hexagon preprint \texttt{hexagon:2612.00226v5}, \url{https://hexagonmath.org/pdf/2612.00226v5} (December 2026).

\bibitem{Vex26}
vexpaer,
\emph{Exact Asymptotic GHZ Entanglement Cost of Toroidal, Prism, and M\"obius Quantum Networks: Sharp Parity Transitions via Euclidean Spectral Geometry},
Preprint, December 13, 2026, commit \texttt{a3dfb5f3db21979267751071e8b1df24b5c6a71c},
\url{https://github.com/vexpaer/justsomepaper/blob/a3dfb5f3db21979267751071e8b1df24b5c6a71c/papers/toroidal-prism-mobius-quantum-networks-asymptotic-rank/paper.tex}.

\bibitem{WCLG26}
Z.~Wang, Y.~Cao, H.~Li, and X.-S.~Gao,
\emph{Three-Block Bounds for the Asymptotic Rank of Weighted Graph Tensors},
arXiv:2611.37796v1 (November 30, 2026).

\bibitem{WZ26}
A.~Wigderson and J.~Zuiddam,
\emph{Asymptotic spectra: theory, applications, and extensions},
Bull.\ Amer.\ Math.\ Soc.\ \textbf{63} (2026), 199--331.

\bibitem{Zho26}
H.~Zhou,
\emph{Asymptotic rank of weighted graph tensors via completely positive bounds},
arXiv:2610.34273v3 (November 11, 2026).

\bibitem{Zho26b}
H.~Zhou,
\emph{Asymptotic Spectral Geometry and the Complexity of Tensors},
arXiv:2611.38525v2 (December 2, 2026).

\end{thebibliography}
\end{document}